\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=false]{hyperref}
\usepackage{microtype}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\cl}{\operatorname{cl}}
\newcommand{\sm}{\Sigma}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\begin{document}
\title{Real sparse paving matroids in which every point lies\\ in more multiple than simple hyperplanes}
\hypersetup{pdftitle={Real sparse paving matroids in which every point lies in more multiple than simple hyperplanes},pdfauthor={Responsible person: Yufeng Liu}}
\author{Responsible person: Yufeng Liu\\
Hokkaido University\\
ORCID 0009-0006-8032-7848\\
\small (Primarily AI-generated text; no human author claimed)}
\date{Version 2, 27 December 2026}
\maketitle
\begin{abstract}
A hyperplane $H$ of a matroid is called simple if $H\setminus\{e\}$ is a flat for some $e \in H$, and multiple otherwise. Chidiac and Hochst\"attler asked whether every paving matroid of rank $r \ge 4$ has $r-2$ points that belong to at least as many simple as multiple hyperplanes, and whether there are sparse paving matroids of rank $4$ with only a subcubic number of independent hyperplanes. For all $r \ge 3$ and $n \ge 3r^2$ we give a sparse paving matroid of rank $r$ on $n$ elements that is representable over the real numbers, has at most $\binom{n-1}{r-2}$ independent hyperplanes, and in which every point belongs to more multiple than simple hyperplanes. So the answer to the first question is negative in every rank, even for orientable matroids, and the answer to the second question is positive. The matroids come from a cyclic group and are realized on a rational curve; similar point sets are known from the study of ordinary hyperplanes. All theorems are formalized in Lean~4.
\end{abstract}

\section{Introduction}
Let $M$ be a matroid of rank $r$ on a finite set. A hyperplane $H$ of $M$ is \emph{independent} if it is an independent set. It is \emph{simple} if $H\setminus\{e\}$ is a flat for some $e \in H$, and \emph{multiple} if it is not simple. If $r \ge 2$, then every independent hyperplane is simple. The matroid $M$ is \emph{paving} if every circuit has at least $r$ elements, and \emph{sparse paving} if both $M$ and its dual are paving.

Chidiac and Hochst\"attler~\cite{ch} proved that an oriented paving matroid of rank $r \ge 3$ on $n \ge r+5$ elements has at least $\frac{12}{13(r-1)}\binom{n}{r-2}$ independent hyperplanes. For $r = 3$ this is essentially a theorem of Csima and Sawyer~\cite{cs} on simple points of pseudoline arrangements. They asked the following two questions~\cite[Section~4]{ch}.
\begin{quote}
\textbf{Problem 1.} Is there a class of sparse paving matroids of rank $4$ with only a subcubic number of independent hyperplanes?

\textbf{Problem 2.} Does any paving matroid of rank at least $4$ always have $r-2$ points which belong to at least as many simple as multiple hyperplanes?
\end{quote}
They remarked that in rank~$3$ the matroid of $K_4$ is a counterexample to the statement in Problem~2. We prove:

\begin{theorem}\label{thm:main}
Let $r \ge 3$ and $n \ge 3r^2$. There is a sparse paving matroid $M$ of rank $r$ on $n$ elements such that
\begin{enumerate}
\item[(a)] $M$ is representable over $\R$, and hence orientable;
\item[(b)] $M$ has at most $\binom{n-1}{r-2}$ independent hyperplanes;
\item[(c)] every element of $M$ belongs to more multiple than simple hyperplanes.
\end{enumerate}
\end{theorem}

For $r = 4$, part~(b) gives at most $\binom{n-1}{2} < n^2$ independent hyperplanes, so the answer to Problem~1 is yes. By the theorem of Chidiac and Hochst\"attler, the order $n^{r-2}$ in~(b) is the best possible for orientable paving matroids. Part~(c) shows that the answer to Problem~2 is no in every rank, since not a single point has the desired property.

\paragraph{Relation to earlier work.}
A set of $n$ points that spans $\R\mathbb{P}^{r-1}$ and in which every $r-1$ points span a hyperplane is the same as a simple paving matroid of rank $r$ with a real representation. Its independent hyperplanes are the hyperplanes with exactly $r-1$ of the points. These are called \emph{ordinary hyperplanes}. Ball~\cite{ball} ($r = 4$) and Lin and Swanepoel~\cite{ls3,ls} ($r = 4$ and $r \ge 5$) determined the structure of the sets with $O(n^{r-2})$ ordinary hyperplanes and $n$ large. Cosets of finite subgroups of elliptic normal curves and of the smooth points of rational acnodal curves occur there. In such a coset, $r$ points lie on a hyperplane if and only if their sum in the group has a fixed value, and one can see from this that the corresponding matroids are sparse paving. A positive answer to Problem~1 is therefore implicit in this earlier work, although it is not stated there in terms of matroids. For $r \ge 5$ and large $n$, Lin and Swanepoel also show that the minimum number of ordinary hyperplanes is $\binom{n-1}{r-2}-O(n^{\lfloor (r-2)/2\rfloor})$, where the implied constant depends on $r$, so~(b) is asymptotically optimal among real paving matroids. Our matroids are of the same kind. What we add is the negative answer to Problem~2, and an elementary proof that works for all $n \ge 3r^2$ and has been checked by a computer.

If orientability is not required, then both problems have simpler answers in rank~$4$. In a Steiner quadruple system every $3$-subset of the $n$ points is contained in exactly one block of size~$4$. For $n \ge 8$ the blocks are the hyperplanes of a sparse paving matroid of rank~$4$, all of them are multiple, and there is no independent hyperplane. Such systems exist for all $n \equiv 2,4 \pmod 6$~\cite{hanani}, and the case $n = 8$ is the binary affine cube $AG(3,2)$. By the theorem of Chidiac and Hochst\"attler these matroids are not orientable for $n \ge 10$.

\section{The matroids}
Let $r \ge 3$ and $n \ge r+1$. For a finite set $S \subseteq \Z_n = \Z/n\Z$ let $\sm(S)$ be the sum of its elements. Let $c \in \Z_n$. We call an $r$-subset $B$ of $\Z_n$ with $\sm(B) = c$ a \emph{block}. Let $M_c$ be the set system on $\Z_n$ whose independent sets are all subsets with at most $r-1$ elements and all $r$-subsets that are not blocks. We first show that $M_c$ is a matroid with a real representation.

For $z \in \C$ let
\[
w(z) = (1+z^r,\ z,\ z^2,\ \dots,\ z^{r-1}) \in \C^r .
\]

\begin{lemma}\label{lem:complex}
\begin{enumerate}
\item[(a)] Let $z_1,\dots,z_r \in \C$ be distinct. The vectors $w(z_1),\dots,w(z_r)$ are linearly dependent if and only if $(-1)^rz_1z_2\cdots z_r = 1$.
\item[(b)] If $k \le r-1$ and $z_1,\dots,z_k \in \C$ are distinct and nonzero, then $w(z_1),\dots,w(z_k)$ are linearly independent.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) The vectors are dependent if and only if there is a nonzero $v = (v_0,\dots,v_{r-1})$ such that the polynomial
\[
P_v(x) = v_0(1+x^r)+v_1x+\cdots+v_{r-1}x^{r-1}
\]
vanishes at $z_1,\dots,z_r$. Let $L(x) = (x-z_1)\cdots(x-z_r)$. If $P_v$ vanishes at these points, then $P_v-v_0L$ has degree less than $r$ and $r$ zeros, so $P_v = v_0L$. Since $v \ne 0$, we have $v_0 \ne 0$, and the constant terms give $1 = (-1)^rz_1\cdots z_r$. Conversely, if this equation holds, then the constant term and the leading coefficient of $L$ are both~$1$, so $L = P_v$ for some $v$ with $v_0 = 1$.

(b) The coordinates with the numbers $1,\dots,k$ form the matrix $(z_i^j)_{1 \le i,j \le k}$, whose determinant is a Vandermonde determinant times $z_1\cdots z_k$.
\end{proof}

For $s \in \C$ with $|s| = 1$ let $u(s) = s^{-r}w(s^2)$. The coordinates of $u(s)$ are $s^{-r}+s^r$ and $s^{2k-r}$ for $1 \le k \le r-1$.

\begin{lemma}\label{lem:real}
Let $|s_1| = \cdots = |s_k| = 1$. The vectors $u(s_1),\dots,u(s_k)$ are linearly dependent over $\R$ if and only if $w(s_1^2),\dots,w(s_k^2)$ are linearly dependent over $\C$.
\end{lemma}
\begin{proof}
The factors $s_i^{-r}$ do not matter over $\C$, so we have to compare dependence of the $u(s_i)$ over $\R$ and over $\C$. Complex conjugation fixes the coordinate $s^{-r}+s^r$ and exchanges $s^{2k-r}$ and $s^{2(r-k)-r}$. So it acts on all vectors $u(s)$ by the same permutation of the coordinates. If $\sum_i g_iu(s_i) = 0$ with $g_i \in \C$, then conjugation and this permutation give $\sum_i\overline{g_i}u(s_i) = 0$. Hence the real parts and the imaginary parts of the $g_i$ are also the coefficients of linear relations.
\end{proof}

\begin{lemma}\label{lem:rep}
$M_c$ is a matroid of rank $r$ that is representable over $\R$.
\end{lemma}
\begin{proof}
Let $\zeta = e^{2\pi i/n}$ and let $\omega \in \C$ with $\omega^r = (-1)^r\zeta^{-c}$. Then $|\omega| = 1$. For $j \in \Z_n$ let $s_j$ be a square root of $\omega\zeta^j$. The numbers $s_j^2$ are distinct, and for an $r$-subset $S$ of $\Z_n$ we have $(-1)^r\prod_{j \in S}s_j^2 = \zeta^{\sm(S)-c}$. By Lemmas~\ref{lem:complex} and~\ref{lem:real}, the vectors $u(s_j)$ with $j \in S$ are dependent over $\R$ if and only if $S$ is a block, and any $r-1$ of the vectors $u(s_j)$ are independent. The vectors $u(s_j)$ lie in a real vector space of dimension $r$: the space of all vectors in $\C^r$ for which conjugation acts as the permutation in the proof of Lemma~\ref{lem:real}. So $M_c$ is the matroid of these vectors, and its rank is at most~$r$. The rank is equal to $r$, because an $(r-1)$-subset $S$ is contained in at most one block and $n \ge r+1$.
\end{proof}

We call an $(r-1)$-subset $S$ of $\Z_n$ \emph{closed} if $c-\sm(S) \in S$.

\begin{lemma}\label{lem:hyp}
The matroid $M_c$ is sparse paving. The independent hyperplanes of $M_c$ are the closed $(r-1)$-subsets, and they are also the simple hyperplanes. The multiple hyperplanes are the blocks.
\end{lemma}
\begin{proof}
All sets with fewer than $r$ elements are independent, so $M_c$ is paving. The circuits with $r$ elements are the blocks. Two different blocks have at most $r-2$ common elements, since a block is determined by $r-1$ of its elements. So $M_c$ is sparse paving (see~\cite[Section~4]{ch}).

Let $S$ be an $(r-1)$-subset and let $x = c-\sm(S)$. If $x \in S$, then $S$ is contained in no block, and $S$ is a flat. If $x \notin S$, then $S\cup\{x\}$ is the only block that contains $S$, and $\cl(S) = S\cup\{x\}$. Every hyperplane is the closure of an $(r-1)$-subset. So the hyperplanes are the closed $(r-1)$-subsets and the blocks. The former are independent and hence simple. If $B$ is a block and $e \in B$, then $\cl(B\setminus\{e\}) = B$, so $B\setminus\{e\}$ is not a flat, and $B$ is multiple.
\end{proof}

\section{Counting}
For $a \in \Z_n$ let $s(a)$ be the number of closed $(r-1)$-subsets that contain $a$, and let $m(a)$ be the number of blocks that contain~$a$. These are the numbers of simple and of multiple hyperplanes of $M_c$ through~$a$.

\begin{lemma}\label{lem:count}
For all $a \in \Z_n$ we have
\begin{enumerate}
\item[(a)] $\binom{n-1}{r-2} = s(a)+(r-1)\,m(a)$;
\item[(b)] $s(a) \le 3\binom{n-1}{r-3}$.
\end{enumerate}
\end{lemma}
\begin{proof}
(a) There are $\binom{n-1}{r-2}$ subsets $S$ with $r-1$ elements and $a \in S$. If $S$ is not closed, then $S$ is contained in exactly one block. A block that contains $a$ arises in this way from $r-1$ sets $S$, and none of these is closed.

(b) Let $S$ be closed with $a \in S$ and let $x = c-\sm(S) \in S$. Suppose first that $x = a$. Choose $y \in S\setminus\{a\}$ and let $T = S\setminus\{a,y\}$. From $\sm(S)+a = c$ we get $y = c-2a-\sm(T)$. So $T$ determines $S$, and there are at most $\binom{n-1}{r-3}$ such sets~$S$. Now suppose that $x \ne a$ and let $T = S\setminus\{a,x\}$. From $\sm(S)+x = c$ we get $2x = c-a-\sm(T)$. This equation has at most two solutions $x \in \Z_n$. So there are at most $2\binom{n-1}{r-3}$ such sets~$S$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $n \ge 3r^2$. We first show that $m(a) > s(a)$ for all $a$ and all~$c$. Suppose that $m(a) \le s(a)$. Lemma~\ref{lem:count} gives
\[
\binom{n-1}{r-2} \le r\,s(a) \le 3r\binom{n-1}{r-3}.
\]
Since $(r-2)\binom{n-1}{r-2} = (n-r+2)\binom{n-1}{r-3}$, it follows that $n-r+2 \le 3r(r-2)$, that is, $n \le 3r^2-5r-2$. This is a contradiction.

It remains to choose $c$. An $(r-1)$-subset $S$ is closed for at most $r-1$ values of~$c$, namely for $c = \sm(S)+x$ with $x \in S$. So the total number of closed sets for all $n$ values of $c$ is at most $(r-1)\binom{n}{r-1} = n\binom{n-1}{r-2}$. Hence for some $c$ there are at most $\binom{n-1}{r-2}$ closed sets. By Lemmas~\ref{lem:rep} and~\ref{lem:hyp} the matroid $M_c$ has all the properties in Theorem~\ref{thm:main}. Real matroids are orientable.
\end{proof}

\begin{remark}
Chidiac and Hochst\"attler wrote that it seems possible that in rank at least $4$ ``always at least a linear fraction of the hyperplanes'' is independent~\cite[Section~4]{ch}. If this means a constant fraction, then it is false for every $r \ge 4$, also for orientable paving matroids. Every $(r-1)$-subset lies in exactly one hyperplane, so $M_c$ has at least $\frac1r\binom{n}{r-1}$ hyperplanes, and at most $\binom{n-1}{r-2}$ of them are independent. The quotient is at most $r(r-1)/n$. The example in~\cite{ch} of $n-1$ points in general position in a hyperplane and one further point shows that the fraction can also be close to~$1$.
\end{remark}

\section{Formalization in Lean~4}\label{sec:formal}
{\raggedright Theorem~\ref{thm:main} and the answers to both problems are formalized in Lean~4 (v4.36.0)~\cite{lean} with Mathlib~\cite{mathlib}. The definitions of simple, independent and multiple hyperplanes and the statements of the two problems come from the formalization of~\cite{ch} in the repository \emph{formal-papers-2021}~\cite{fp}, where the problems are listed as open. The code is in the directory \path{paving-hyperplanes} of \url{https://github.com/wray-lee/oeis-conjectures-lean} at commit \texttt{457a52c33488c96724c375c742994d209bc52e90}. The main theorems are:\par}
{\footnotesize
\begin{verbatim}
theorem CH.main {r n : N} (hr : 3 <= r) (hn : 3 * r ^ 2 <= n) :
    exists M : Matroid (Fin n), M.E = Set.univ /\ M.IsRepresentableOver R /\
      M.IsOrientable /\ M.IsSparsePaving /\ M.rank = r /\
      {H : Set (Fin n) | IsIndepHyperplane M H}.ncard <= (n - 1).choose (r - 2) /\
      forall a, {H : Set (Fin n) | IsSimpleHyperplane M H /\ a in H}.ncard <
        {H : Set (Fin n) | IsMultipleHyperplane M H /\ a in H}.ncard
theorem CH.problem_one : ProblemOneSubcubicRankFourSparsePaving
theorem CH.problem_two.{u} {r : N} (hr : 4 <= r) :
    exists (A : Type u) (M : Matroid A), M.Finite /\ M.IsRepresentableOver R /\
      M.IsOrientable /\ M.IsSparsePaving /\ M.rank = r /\
      {e in M.E | HasAtLeastSimpleAsMultipleHyperplanes M e} = {}
theorem CH.not_problem_two.{u} : not ProblemTwoSimpleVsMultiplePoints.{u}
\end{verbatim}
}
(ASCII notation is used above for readability; the Lean source uses Unicode symbols.) The formal proof follows the text above. The formal version of Lemma~\ref{lem:count}(a) is an inequality, which is sufficient. The file \path{Proofs/Check/ChCheck.lean} runs \texttt{\#print axioms} on these four theorems and outputs only \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. There is no \texttt{sorry}, no \texttt{native\_decide}, and no additional axiom. The remark in the previous section, the optimality statements, and the comparison with Steiner quadruple systems in the introduction are not formalized.

We searched for earlier results on 27 December 2026 on arXiv, Zenodo, and GitHub, with a web search, and in the works that cite~\cite{ch} according to OpenAlex and Semantic Scholar. Apart from the results on ordinary hyperplanes described in the introduction, we found no answer to the two problems.

\section*{Acknowledgments}
This note and the accompanying Lean formalization are primarily AI-generated (produced with Claude, Anthropic, and Gemini, Google; Version~1 was reviewed with Gemini) under the direction of the responsible person, Yufeng Liu (Hokkaido University, ORCID \texttt{0009-0006-8032-7848}); no human author is claimed.

\end{document}